\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip22\p@}{}{}
\makeatother
\usepackage{lmodern,amssymb,mathtools,booktabs,tabularx,array,enumitem,needspace,microtype,tikz,xurl}
\usepackage[textwidth=157mm,textheight=239mm,centering]{geometry}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{173B59}
\definecolor{sea}{HTML}{00726B}
\definecolor{rust}{HTML}{A13B1D}
\definecolor{mist}{HTML}{E8F3F4}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,linktoc=all,bookmarksnumbered=true]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\result}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resultproof}[1]{\hyperref[#1]{\textit{proof}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\panel}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\figcap}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent\small\textsc{Figure \thefigure.} #2\par}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf1}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\spanop}{span}

\title[Windability and matchings circuits]{The V\'amos matroid separates windability from matchings circuits}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The Vámos matroid separates windability from matchings circuits},pdfsubject={Windability and matchings circuits},pdfkeywords={Windability and matchings circuits}}
\begin{document}
\begin{abstract}
The basis indicator of the V\'amos matroid is even-windable, yet no nonnegative matchings circuit has its support. This answers McQuillan's expressibility question. The obstruction survives powers, identification of variables in pairs and coefficientwise limits on a fixed graph. On the four distinguished blocks the smallest possible maximum error in normalized subset ranks is $1/10$. A single matching construction attains the sharp error in every $\ell_p$ norm.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\par\removelastskip
\endgroup
\smallskip
\begin{center}
\textsc{Table of results}\par\smallskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.264\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}@{}}
\toprule
\panel{Hypotheses}&\panel{Conclusion}&\panel{Result / proof}\\
\midrule
V\'amos bases & Even-windable, with no matchings circuit & \result{thm:vamos}{Thm.}, \resultproof{pr:vamos}\\
Any windable support & Strong base orderability of both extreme layers & \result{prop:strong}{Prop.}\\
Grouped variables and powers & Separation in every fixed topology & \result{thm:matching-limits}{Thm.}\\
Four block ranks & Sharp normalized $\ell_\infty$ distance $1/10$ & \result{thm:distance}{Thm.}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}
\medskip
\noindent\begin{minipage}{\linewidth}\centering

\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (2,3.55) {\panel{Five missing bases}};
\node at (7.35,3.55) {\panel{A matching of the differences}};
\node at (12.45,3.55) {\panel{The rank obstruction}};
\foreach \t/\x/\y in {A/.5/2.73,B/3.5/2.73,C/.5/.55,D/3.5/.55}
 \node[draw=ink,circle,fill=mist,inner sep=4pt] (\t) at (\x,\y) {$\t$};
\draw[rust,very thick] (A)--(B)--(C)--(A)--(D)--(B);
\draw[sea,thick,dashed] (C)--node[below] {basis} (D);
\foreach \u/\x/\y in {A/5.95/2.73,B/8.75/2.73,C/5.95/.55,D/8.75/.55}{
 \draw[fill=mist,draw=none,rounded corners=5pt] (\x-.64,\y-.28) rectangle (\x+.64,\y+.28);
 \coordinate (\u1) at (\x-.35,\y);
 \coordinate (\u2) at (\x+.35,\y);
 \node at (\x,\y) {\scriptsize $\u$};
}
\draw[sea,very thick] (A1) to[bend left=58] (A2);
\draw[ink,very thick] (B1)--(C2) (B2)--(D2) (D1) to[bend left=39] (C1);
\foreach \x in {A1,B1,D2,C1}\fill[ink] (\x) circle(3pt);
\foreach \x in {A2,C2,B2,D1}\draw[ink,fill=white,thick] (\x) circle(3pt);
\node[align=center] at (12.45,2.64) {Five solid edges\\ $5\cdot 3=15$};
\node[font=\large,rust] at (12.45,1.74) {$\boldsymbol{<}$};
\node[align=center] at (12.45,.75) {$2+2+4+4+4=16$\\ $A,B,CD,ABC,ABD$};
\end{tikzpicture}
\figcap{fig:swap}{Each letter stands for two elements. A solid edge at left joins a forbidden pair of blocks. In the middle, choosing one endpoint of each matching edge gives a basis and its complement. All sixteen choices work. On the right, the ranks violate Ingleton's inequality by one.}
\end{minipage}\par\clearpage

\section{A windable function on eight bits}\label{sec:vamos}
McQuillan~\cite[abstract and Theorem 6]{McQ} asked whether windability is equivalent to expressibility by matchings circuits. He proved this for functions of arity three and proved that every matchings circuit is windable~\cite[Lemma 28]{McQ}. We separate the two classes by looking first at pairs of configurations and then at the support of a single configuration.
A \emph{matchings circuit} is a finite graph fragment with labelled
outgoing edges, nonnegative edge weights and nonnegative vertex
fugacities. Its signature assigns to each outgoing-edge selection the
weighted sum of internal matchings completing that selection. An
unmatched vertex contributes its fugacity. Zero fugacities require
perfect matchings. Internal graphs may be nonplanar and arbitrarily
large. This is the expressibility notion in~\cite[Section 7]{McQ}.

For binary configurations, write $x^S$ for flipping the coordinates
in $S$, and $D(x,y)=\{i:x_i\ne y_i\}$. A nonnegative function $F$ is
\emph{windable} if there are nonnegative numbers $B(x,y,\mathcal P)$,
indexed by partitions of $D(x,y)$ into singletons and pairs, with
\begin{equation}\label{eq:windability}
 \sum_{\mathcal P}B(x,y,\mathcal P)=F(x)F(y),\qquad
 B(x,y,\mathcal P)=B(x^S,y^S,\mathcal P)\quad(S\in\mathcal P).
\end{equation}
It is \emph{even-windable} when only pairs are needed. These are
McQuillan's definitions~\cite[Definition 2 and Section 3]{McQ}.
The invariance concerns the same partition after a swap. A choice made separately for each pair would be weaker.

Partition $[8]$ into
\[
 A=\{1,2\},\quad B=\{3,4\},\quad C=\{5,6\},\quad D=\{7,8\},
\]
and let $\mathcal B_V$ consist of all four-element subsets except
\begin{equation}\label{eq:vamos-nonbases}
 A\cup B,\quad A\cup C,\quad A\cup D,\quad B\cup C,\quad B\cup D.
\end{equation}
These are the $65$ bases of the rank-four V\'amos matroid. Any two
excluded sets intersect in at most two elements, which verifies basis
exchange. Among two candidate exchanges sharing three elements, at
most one is excluded. Write $F_V=\1_{\mathcal B_V}$, identifying a set
with its incidence vector.
\begin{theorem}[A negative answer to the matchings-circuit question]
\label{thm:vamos}
The function $F_V$ is even-windable. No nonnegative matchings circuit
has support $\mathcal B_V$. In particular, windability is strictly
more general than expressibility by matchings circuits, even for
homogeneous zero--one functions.
\end{theorem}
The proof has two independent steps. A fractional covering by
pair transversals gives the complete decomposition
\eqref{eq:windability}. A generic skew-symmetric matrix then shows
that a homogeneous matching support must be linearly representable. The V\'amos ranks violate Ingleton's inequality. The matroid and its
nonrepresentability are classical~\cite{Branden}. Wagner and Wei also
proved that its basis polynomial has the half-plane property~\cite{WW}.

\section{Pairing the differences}\label{sec:pair}
Fix the coordinates on which two bases agree. Let $T$ be their common
one-set and $E$ their disagreement set, with $|E|=2m$. Their remaining
one-sets are complementary $m$-subsets $S,E\setminus S$. Call $S$
feasible when both $T\cup S$ and $T\cup(E\setminus S)$ are bases.
For a perfect matching $\mathcal P$ of $E$, let
$\mathcal T(\mathcal P)$ be its transversals, which choose one endpoint
of each pair. It suffices to find constants $c_{\mathcal P}\ge0$ with
\begin{equation}\label{eq:vamos-cover}
 \1_{\{S\text{ feasible}\}}
   =\sum_{\mathcal P}c_{\mathcal P}
            \1_{\{S\in\mathcal T(\mathcal P)\}}.
\end{equation}
Indeed, a swap on one pair keeps a transversal a transversal. Since
$T$ and $E$ also remain fixed, the same constants give both
identities in~\eqref{eq:windability}.

\begin{lemma}\label{lem:vamos-cover}
Every agreement fiber of $F_V(x)F_V(y)$ has a covering
\eqref{eq:vamos-cover}.
\end{lemma}
\begin{proof}
Consider fibers containing at least one feasible set. On every other fiber take all weights zero. For $m=0,1$ the empty or unique matching has weight one. For $m=2$,
there are either all six two-subsets or four of them, obtained by
excluding one complementary pair. In the first case give each of the
three matchings weight $1/2$. In the second case use the matching
whose pairs are the two excluded subsets, with weight one.
To see that these exhaust the fibers, an excluded completion must be
one of~\eqref{eq:vamos-nonbases}. If $T$ meets two different distinguished pairs,
there is at most one such completion. If $T$ is a distinguished pair,
the excluded completions are whole distinguished pairs in $E$. When
two occur they are complementary.

For $m=3$, the fixed one-coordinate and fixed zero-coordinate leave
at most two excluded complementary pairs of triples. If those fixed
coordinates are mates in a distinguished pair, there are none.
Otherwise a forbidden completion must use the fixed one's mate and
one of at most two whole remaining pairs. With no exclusion give all
$15$ matchings weight $1/6$. With one excluded complementary pair,
there are nine admissible matchings, each with weight $1/4$. A feasible
triple is a transversal of six matchings in total and of four
that avoid the excluded pair. Indeed, to be transverse to both splits, a matching must pair each intersection cell with the diagonally opposite cell. The two cell sizes on either side are one and two, giving $1!\,2!=2$ common matchings. With two exclusions, relabel so that the
excluded triples are $123,456,145,236$. Give weight $1/2$ to
\begin{equation}\label{eq:vamos-six}
 (12)(36)(45),\quad(13)(26)(45),\quad
 (14)(23)(56),\quad(15)(23)(46).
\end{equation}
Every remaining triple is a transversal of exactly two of these four
matchings. This also follows by expanding the four products
$\prod_{ij\in\mathcal P}(z_i+z_j)$. Each feasible squarefree cubic has
coefficient two, and the four excluded cubics have coefficient zero.

For $m=4$ return to Figure~\ref{fig:swap}. Complementation turns the five exclusions
in~\eqref{eq:vamos-nonbases} into all six unions of two distinguished
pairs. Thus a feasible four-set has occupation profile $(1,1,1,1)$ or
$(2,1,1,0)$ across $A,B,C,D$. Use the $32$ perfect matchings having
exactly one distinguished pair. After contracting the other three
distinguished pairs, their remaining edges form a triangle. Give each
of these matchings weight $1/8$.

A four-set of profile $(1,1,1,1)$ is a transversal in eight cases.
Choose the internal pair in four ways and the triangle orientation in
two. For profile $(2,1,1,0)$ choose either singleton block for the internal pair. The selected and unselected vertices in the other singleton block must meet the empty and full blocks respectively. Each choice has two possibilities, and the remaining two vertices are then paired. This gives $2\cdot2\cdot2=8$ matchings. A set of
profile $(2,2,0,0)$ is never a transversal, since it contains both or
neither endpoints of the internal pair. This proves
\eqref{eq:vamos-cover} in the last fiber.
\end{proof}
The eight-coordinate step explains the uniform weights. Although
$C\cup D$ is a basis, its complement is not. Passing to the pair
product restores the symmetry among the six pair-unions.

\section{The largest sets in a matching support}\label{sec:represent}
The support obstruction follows by pivoting a Tutte matrix. See~\cite[Section 2]{KW} for the linear delta-matroid formulation.
\begin{lemma}\label{lem:matching-support}
The maximum-cardinality sets in the support of any nonzero
nonnegative matchings-circuit signature form the bases of a matroid
representable over $\Q$. In particular, every homogeneous matching
support is a rationally representable matroid basis family.
\end{lemma}
\begin{proof}
Let $r$ be the largest supported cardinality. McQuillan's
parity-extension gadget removes all vertex fugacities~\cite[Lemma 26]{McQ}. Pin its extra parity edge to $r\bmod2$. This retains all supported
$r$-sets and introduces no larger set. Discard zero-weight edges.
Replacing an outgoing edge at $v$ by the path $v,s,t$ and an outgoing
edge at $t$ makes its terminal distinct, without changing its selected
or unselected status at $v$. Hence we may assume all outgoing edges
have distinct terminals $E$ and the circuit counts perfect matchings.
A subset $S\subseteq E$ is feasible exactly when the induced graph on
$V\setminus S$ has a perfect matching.

Let $K$ be the generic Tutte matrix of the internal graph over the
rational-function field in independent edge variables. Its Pfaffian
has one distinct monomial for each perfect matching, so
$\det K[U]\ne0$ exactly when the induced graph on $U$ has a perfect
matching. Fix a feasible $r$-set $S_0$ and set $J=V\setminus S_0$.
The principal pivot transform $K*J$ is skew-symmetric and satisfies
\[
 \det (K*J)[U]=\frac{\det K[J\mathbin\triangle U]}{\det K[J]}.
\]
Indeed the transform exchanges $x_j,y_j$ for $j\in J$ in $y=Kx$. The determinant of the map from $x$ to the input with coordinates exchanged on $J$ is $\det K[J]$. Exchanging next on $U$ gives the same input as exchanging on $J\triangle U$ in one step. The determinant ratio follows. See also
\cite[Lemma 2]{KW}. Restrict $K*J$ to $E$, obtaining a skew-symmetric
matrix $L$. Then $L[U]$ is nonsingular exactly when
$S_0\mathbin\triangle U$ is supported in the parity-restricted signature.

If $i,j$ lie outside $S_0$, the set
$S_0\cup\{i,j\}$ has cardinality $r+2$ and is unsupported. Thus
$L_{ij}=0$. In the order $S_0,E\setminus S_0$, write
\[
 L=\begin{pmatrix}H&C\\-C^{\mathsf T}&0\end{pmatrix}.
\]
For $U\subseteq S_0$ and $W\subseteq E\setminus S_0$ of the same size,
$\det L[U\cup W]=\det C[U,W]^2$. In its Pfaffian every vertex of $W$
must be paired with a vertex of $U$, so the entries of $H$ make no
contribution. Therefore $[I\mid C]$ represents exactly the supported
$r$-sets. Its minor on $(S_0\setminus U)\cup W$ is the corresponding
minor of $C$, up to sign. Finally specialize the edge variables to
rational numbers avoiding the finitely many nonzero numerators and
denominators of these minors. All supported and unsupported sets are
preserved, giving a representation over $\Q$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:vamos}]\label{pr:vamos}
Lemma~\ref{lem:vamos-cover} proves even-windability. For
nonrepresentability write $r$ for the V\'amos rank and abbreviate unions
by juxtaposition. Every representable matroid satisfies Ingleton's
inequality~\cite[Lemma 3.1]{Branden},
\begin{equation}\label{eq:vamos-ingleton}
 r(AB)+r(AC)+r(AD)+r(BC)+r(BD)
 \ge r(A)+r(B)+r(CD)+r(ABC)+r(ABD).
\end{equation}
Here the left side is $5\cdot3=15$, while the right side is
$2+2+4+4+4=16$. Thus the rank function violates
\eqref{eq:vamos-ingleton}, and Lemma~\ref{lem:matching-support}
excludes every nonnegative circuit with this support.
\end{proof}

\begin{corollary}\label{cor:vamos-parallel}
Replacing each element of the V\'amos matroid by any nonempty parallel
class gives an even-windable basis indicator whose support has no
nonnegative matchings-circuit representation. The same exclusion holds
after any positive external field. These give connected examples of
arbitrarily large arity.
\end{corollary}
\begin{proof}
A basis chooses at most one copy from each parallel class. For two
bases, use Lemma~\ref{lem:vamos-cover} on their projected bases and lift
each pair to the selected copies. If both bases use the same class
through different copies, add that pair as a forced part. These
assignments preserve the partition weights under every swap, proving
even-windability. Deleting all but one element of each class recovers
$V_8$, so representability of the extension would contradict
\eqref{eq:vamos-ingleton}. Parallel extension preserves connectedness,
and positive fields preserve both support and
\eqref{eq:windability}.
\end{proof}
\begin{proposition}[Strong base orderability]\label{prop:strong}
The largest sets in the support of a nonzero windable function form the bases of a strongly base-orderable matroid. The same conclusion holds for its smallest sets.
\end{proposition}
\begin{proof}
For two largest sets $X,Y$, choose a partition of positive mass. No block can be a singleton or a pair on one side of $X\triangle Y$, since flipping it would enlarge one of the sets. The blocks therefore match $X\setminus Y$ to $Y\setminus X$. Every subcollection can be flipped successively with the same positive mass. Extending the matching by the identity on $X\cap Y$ gives a bijection exchanging every subset, in particular the singletons required for basis exchange. Complementation proves the minimum case.
\end{proof}

The rank obstruction also gives a nonhomogeneous, monotone example. Define
\begin{equation}\label{eq:vamos-completions}
 I_V(S)=|\{B\in\mathcal B_V:S\subseteq B\}|.
\end{equation}
To see windability, attach the binary function $\1_{\{s\le b\}}$ to
each coordinate of $F_V$ and sum over the $b$ variables. Every
nonnegative binary function is windable, and circuit contraction
preserves windability~\cite[Lemma 16]{McQ}. The support of $I_V$ is the
independence complex of $V_8$, whose largest sets are its bases.
Lemma~\ref{lem:matching-support} excludes a matchings circuit for $I_V$.

\section{Powers, grouped fields, and coefficientwise limits}\label{sec:limits}
Write $p_V(z)=\sum_{B\in\mathcal B_V}\prod_{i\in B}z_i$. Identifying the
variables within $A,B,C,D$ gives the specialized V\'amos polynomial
\begin{equation}\label{eq:specialized-vamos}
 h(a,b,c,d)=c^2d^2+4(a+b+c+d)(abc+abd+acd+bcd).
\end{equation}
This is the classical four-variable specialization, up to permutation
of variables~\cite{Kummer}. Its half-plane property follows
from~\cite{WW}. Br\"and\'en used its scaled rank obstruction to exclude
definite determinantal representations of all powers~\cite{Branden}.
We establish the corresponding obstruction for matching circuits,
including their limits, and compute the distance between the four-label ranks in Section~\ref{sec:distance}.

A circuit with signature $F$ and terminal labels $\ell:E\to[d]$
gives the partition polynomial
\begin{equation}\label{eq:grouped-terminal}
 Q(z)=\sum_{x\in\{0,1\}^{E}}F(x)
           \prod_{e\in E}z_{\ell(e)}^{x_e}.
\end{equation}
We refer to~\eqref{eq:grouped-terminal} as a grouped terminal
polynomial in this section. Each terminal carries one label. Arbitrarily
many terminals may share it. Internal weights and fugacities are fixed independently of $z$.
For a nonzero polynomial $P(z)=\sum_u p_u z^u$ with $p_u\ge0$, define
its Newton polytope $\mathcal N(P)=\conv\{u:p_u>0\}$ and its count law
at field $z>0$ by $\pi_{P,z}(u)=p_u z^u/P(z)$. Total variation is
$\|\pi-\sigma\|_{\rm TV}=\frac12\sum_u|\pi(u)-\sigma(u)|$.

\begin{theorem}[Powers and limits of matching models]\label{thm:matching-limits}
Let $T$ be a nonzero polynomial with nonnegative coefficients, and
write $T_{\max}$ for its highest-degree homogeneous part. Suppose
$\mathcal N(T_{\max})$ equals the Newton polytope of $z^v p_V^m$ in
eight variables, or of $z^v h^m$ in four variables, where $m\ge1$ and
$v$ has nonnegative integer entries. Every nonzero grouped terminal
polynomial $Q$ satisfies
\begin{equation}\label{eq:newton-exclusion}
 \mathcal N(Q)\ne\mathcal N(T).
\end{equation}
Consequently, no finite $C$ gives $C^{-1}T(z)\le Q(z)\le CT(z)$ for all
$z>0$, and
\begin{equation}\label{eq:tv-exclusion}
 \sup_{z>0}\|\pi_{Q,z}-\pi_{T,z}\|_{\rm TV}=1.
\end{equation}
For any fixed finite circuit topology and terminal labelling,
$T/T(\1)$ also lies outside the coefficientwise closure of the
normalized polynomials $Q/Q(\1)$. In particular, its coefficient law
has a positive, topology-dependent total-variation distance from all
such normalized circuit laws.
\end{theorem}
The theorem allows repeated labels, arbitrary replication, arbitrary
nonnegative lower-degree terms, and weights that tend to zero or
infinity. In particular it applies to all powers of
$\sum_S I_V(S)z^S=p_V(\1+z)$, since their highest parts are $p_V^m$. Its last assertion fixes the graph
before taking the limit. Approximation by graphs of unbounded size on
a bounded set of fields is a separate question.

For a homogeneous polynomial $P$, put
\begin{equation}\label{eq:support-rank}
 r_P(S)=\max_{u\in\mathcal N(P)}\sum_{i\in S}u_i
       =\lim_{t\to\infty}\frac{\log P(t^{\1_S})}{\log t}.
\end{equation}
The maximum-degree terms of a grouped polynomial $Q$ come from the
largest supported terminal selections. Lemma~\ref{lem:matching-support}
represents this upper layer by a rational matrix. Let $V_i$ be the
span of columns with label $i$. Then
\begin{equation}\label{eq:group-rank}
 r_{Q_{\max}}(S)=\dim\sum_{i\in S}V_i.
\end{equation}
Indeed a largest independent subset of the columns with labels in $S$ extends to a basis. Thus every linear rank inequality applies to the grouped support.
A \emph{balanced} linear rank inequality has coefficients whose sum
over sets containing any fixed label is zero. It is unchanged by
adding a modular function $S\mapsto\sum_{i\in S}v_i$.
Ingleton's inequality~\eqref{eq:vamos-ingleton} is balanced.
The following lemma explains why the same restriction survives
arbitrary changes of weights on a fixed graph.

\begin{lemma}[Minimum-cost supports and limits]\label{lem:valued-support}
Assign integer costs to the edges and unmatched vertices of a fixed
matchings circuit. Among all boundary selections and their
completions, retain the positive-weight configurations of minimum total cost. The
largest boundary selections in their support form the bases of a
matroid representable over $\Q$.

The same conclusion holds for the support of every nonzero
coefficientwise limit of normalized signatures on a fixed topology.
\end{lemma}
\begin{proof}
We first prove the assertion about costs. The weight-preserving
parity-extension gadget in~\cite[Lemma 26]{McQ} transfers each original
configuration, with its cost, to a unique perfect matching with an
extra boundary bit. Pin that bit to the parity of a largest
minimum-cost boundary selection $S_0$, and make terminals distinct as
in Lemma~\ref{lem:matching-support}. This retains $S_0$ and every
minimum-cost selection of its cardinality. A cost on an outgoing
edge is placed on the internal edge $vs$ of its new path $v,s,t$. That edge is used exactly when the outgoing edge at $t$ is selected.

Give each graph edge the weight $z_e t^{c_e}$, with the $z_e$
algebraically independent, and form the Tutte matrix over
$\Q(z_e)((t))$. Its Pfaffians have distinct edge monomials, so the
least exponent of $t$ is exactly the minimum matching cost. Pivot on
$J=V\setminus S_0$ and restrict to the terminals, obtaining $L$.
The principal-Pfaffian pivot identity gives, up to sign,
\[
 \operatorname{Pf}L[U]
   =\frac{\operatorname{Pf}K[J\mathbin\triangle U]}
                {\operatorname{Pf}K[J]}.
\]
Every entry of $L$ has nonnegative valuation, since toggling two
terminals cannot improve the global minimum. Reduce its entries
modulo $t$, obtaining a skew-symmetric matrix $\bar L$ over $\Q(z_e)$.
Its principal submatrix on $U$ is nonsingular exactly when
$S_0\mathbin\triangle U$ has a minimum-cost completion. The residue
therefore preserves precisely the support under consideration.
The zero-block argument of Lemma~\ref{lem:matching-support} now gives
$[I\mid C]$ for its largest layer. Rational specialization completes
the representation.

For the limit assertion, retain the complete matching configurations
$\omega$, a finite set determined by the topology. Their weights are
monomials in the positive edge weights and fugacities, so their
normalized probabilities have the form
\[
 p_j(\omega)=
 \frac{\exp\langle\theta_j,a_\omega\rangle}
      {\sum_\eta\exp\langle\theta_j,a_\eta\rangle},
 \qquad a_\omega\in\Z^s.
\]
Zero parameters may first be approximated by positive ones. Pass to a
subsequence on which this full law converges, and let $I$ be its
positive support. Fix $\omega_0\in I$, and put
$U=\spanop\{a_\omega-a_{\omega_0}:\omega\in I\}$. The log probability
ratios within $I$ converge, so the projection of $\theta_j$ onto $U$
is bounded. For $\eta\notin I$ the corresponding ratio tends to zero.
Consequently $P_{U^\perp}\theta_j$ vanishes on every difference within
$I$ and is strictly negative on every $a_\eta-a_{\omega_0}$ outside
$I$, for sufficiently large $j$. Choose a rational vector with these
finitely many equalities and strict inequalities, and multiply it by
an integer. Its negative defines an integer linear cost whose
minimizing configurations are exactly $I$.

The boundary support of the limiting signature is the projection of
$I$, since all configuration probabilities are nonnegative. The
minimum-cost assertion therefore applies. Keeping the complete law
is essential here. It converts an arbitrary convergent parameter
sequence into one exposed set of configurations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matching-limits}]
Group the eight variables into $A,B,C,D$ when necessary. On these four
blocks the rank function of $T_{\max}$ is $m r_V(S)+v(S)$, so its
Ingleton defect is $-m$. If $\mathcal N(Q)=\mathcal N(T)$, their
maximum-degree faces also agree, and~\eqref{eq:group-rank} contradicts
this defect. This proves~\eqref{eq:newton-exclusion}. More generally,
the argument applies to any homogeneous support violating a balanced
linear rank inequality, and preserves the violation under powers and
monomial multiplication.

For completeness, a separating direction $u$ for two distinct Newton
polytopes has different support-function values
$b_P=\max_{v\in\mathcal N(P)}\langle v,u\rangle$. Along $z=t^u$,
$P(z)=t^{b_P}(c_P+o(1))$ with $c_P>0$. Thus one of the ratios $Q/T$,
$T/Q$ is unbounded. The law with the larger maximum concentrates above
a threshold that exceeds the other law's maximum. This proves
\eqref{eq:tv-exclusion}. One may use only the ten block-indicator
rays occurring in Ingleton's inequality when both polynomials are
homogeneous of the same degree. For a general target, a sufficiently large multiple of $\1$ first
selects the maximum-degree face. Adding a block indicator then
separates the two upper supports. A different maximum degree is
already detected by $u=\1$.

Finally, suppose normalized polynomials on a fixed topology converge
to $T/T(\1)$. Lift them to their normalized binary terminal laws and
pass to a convergent subsequence. The highest-cardinality layer of the lifted limit groups to
$T_{\max}$. By Lemma~\ref{lem:valued-support}, that upper support is
rationally representable. Grouping its columns contradicts the same
Ingleton defect. The closure of these coefficient laws is compact, so exclusion
from it gives the claimed positive distance.
\end{proof}
Kummer proved that the hyperbolicity cone of $h$ is
spectrahedral~\cite{Kummer}. The obstruction above concerns matching
partition polynomials and their count distributions, while that
spectrahedral representation concerns a convex cone.

\section{The distance in four labels}\label{sec:distance}
Let $v$ be the rank of the four blocks of the V\'amos matroid. Compare the fifteen nonempty subset ranks of $v$ with $m^{-1}r_Q$, where $Q$ ranges over homogeneous grouped terminal polynomials of degree $4m$ in four variables. The following sharp distance quantifies the violation in Figure~\ref{fig:swap}.

\begin{theorem}\label{thm:distance}
For $1\le p\le\infty$, with $1/\infty=0$,
\[
 \min_{m\ge1,Q}\|m^{-1}r_Q-v\|_p=10^{1/p-1}.
\]
One circuit with $m=10$ attains the minimum for every $p$.
\end{theorem}
\begin{proof}
The ten terms of \eqref{eq:vamos-ingleton} have coefficients $\pm1$. Since their signed sum increases by at least one, the sum of the ten absolute errors is at least one. H\"older's inequality gives the lower bound.

Write $a,b,c,d$ for the labels and take
\begin{equation}\label{eq:q-ten}
\begin{split}
 Q_*={}&cd\,(a+b+c+d)(abc+abd+acd+bcd)\\
 &\cdot[(a+c)(a+d)(b+c)(b+d)]^4\\
 &\cdot[(bc+bd+cd)(ac+ad+cd)]^3
                  [(a+b+c)(a+b+d)]^3.
\end{split}
\end{equation}
Take a complete bipartite graph with $n$ vertices bearing terminals on one side and $n-k$ internal vertices on the other, all fugacities zero and edge weights one. Its partition polynomial is $(n-k)!e_k$, so every factor is a matching
signature up to a positive constant. Ranks add under products. The singleton ranks are
$(19,19,20,20)$. The five pairs on the left of
\eqref{eq:vamos-ingleton} have rank $31$, while $cd$ has rank $39$.
The ranks of $abc,abd,acd,bcd$ are $(39,39,40,40)$, and the total is
$40$. 
After division by ten, the five positive terms in \eqref{eq:vamos-ingleton} increase by $1/10$, the five negative terms decrease by $1/10$ and every other rank is unchanged.
\end{proof}

\section{Limits with growing graphs}
The minimum-cost argument uses a fixed finite set of configurations. If the topology grows, the separating field in \eqref{eq:tv-exclusion} can move with it.
\begin{question}
Does there exist a sequence of nonnegative matchings circuits with eight labelled terminals and unboundedly many internal vertices whose normalized signatures converge in total variation to the uniform law on the $65$ V\'amos bases?
\end{question}

\end{document}